\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{inputresult}{Input}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\C}{\mathbb{C}}

\newcommand{\LT}{\mathsf{L}}
\usepackage{tikz}

\newcommand{\Herm}{\operatorname{Herm}}

\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\sa}{\mathrm{sa}}
\newcommand{\A}{\mathcal A}
\newcommand{\HH}{\mathcal H}

\newcommand{\Dm}{\mathcal D}
\newcommand{\sw}{\mathsf S}
\newcommand{\sh}{\mathrm{sh}}
\newcommand{\Sch}{\mathcal S}
\newcommand{\Gg}{\mathfrak g}
\newcommand{\kk}{\mathfrak k}
\newcommand{\mat}{\operatorname{Mat}}
\newcommand{\CP}{\mathrm{CP}}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Finite Classical Capacity and Local Tomography},pdfsubject={QR22 v2. Sharp message counts with finite prior assistance},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Finite Classical Capacity and Local Tomography\\[.15em]{\large Sharp message counts with finite prior assistance}}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
How many classical messages can be sent using $b$ sites when the parties initially hold $a$ and $s$ sites of a shared state? We study finite-dimensional causal theories in which circuits built from a calibrated two-site interaction and single-site operations separate states on every finite register. We assume continuous semigroup dynamics on pairs and triples, reversibility on the isolated pair and simultaneous recurrence of all three pair marginals. Under these assumptions, local tomography is equivalent to finite unassisted classical capacity. For fixed $d$, among theories in which local tomography fails, the largest universally guaranteed alphabet has size $d^{b+\min(b,t)}F_{b,t}(1)$, where $d$ is the local Hilbert space dimension, $t=\min(a,s)$ and $F_{b,t}(1)$ counts partial matchings on $b$ arriving and $t$ receiver sites with no receiver--receiver edges. We optimize the shared state within each theory and allow arbitrarily small error at fixed block length. One theory for each $d$ attains this bound for all sizes. In a separate matching model with erasure rate $\lambda>0$, both capacities are finite. As $\lambda\downarrow0$, the unassisted and assisted capacities are asymptotic to $\tfrac12\log_2(1/\lambda)$ and $\log_2(1/\lambda)$, respectively.

\end{abstract}

\section{Introduction}
In ordinary complex quantum theory, sending one $d$-level system communicates one of $d$ basis labels, or one of $d^2$ labels with a shared maximally entangled pair \cite{bw}. Suppose that product measurements on a composite fail to determine its state. Could the extra information increase the classical rate by only a finite number of bits per transmitted site?

We give conditions under which the rate must be infinite. Consider a graph whose vertices are the transmitted sites. A mark on an edge is a two-site state with exactly the same pure one-site marginals as two independent blanks. The sender selects a partial matching and encodes a word over a $d$-letter alphabet on its vertices, including unmatched ones. With four two-level sites this gives $2^4(1+6+3)=160$ labels \cite[Sec.~69.66]{unified}. To decode the matching the receiver must try pairs that may be wrong. A trial on sites 1 and 2, for example, may touch the true edges 13 and 24. We construct a test whose certain rejection of an absent edge or a wrong colour preserves every pair marginal on the code. For every fixed code and tolerance, a single finite circuit attains that tolerance on every codeword.

Prior sharing creates another choice. The sender can choose which physical endpoints of shared pairs to transmit. The visible halves of the Bell states used for dense coding can be moved independently of these endpoints. In Figure~\ref{fig:patterns} the physical links may cross even though the Bell measurements always use the same two pairs. This independence accounts for the product in the sharp bound. Its converse must hold even when the sender selects a route adaptively.

\paragraph{Communication benchmarks.}
Our guessing score for $M$ equiprobable messages is $M$ times the supremum of the mean success probability. It is related to information storability \cite{store}. We define rates by vanishing mean error. Signaling dimension concerns the classical alphabet needed to simulate a whole conditional probability table. The no-hypersignaling principle concerns classical simulation costs under composition \cite{hyper,fw}. Its independence from local tomography in general theories \cite[Fig.~3]{hyper} makes the dynamical hypotheses in our question important. Hyperdense coding in hypersphere theories \cite{massar} exhibits advantages as the local ball dimension varies. Here the elementary type stays fixed as the block length grows.

Bilocal classical theory \cite{bct} and latent quantum composition \cite[Eq.~(2)]{erba} illustrate different ways to carry information beyond product readings. In particular, the dense-coding protocol of Baldij\~ao et al.\ \cite[Sec.~VII A, Eq.~(80)]{tnl} combines a local bit with an independently controlled holistic sign. We ask which joint alphabet is guaranteed by a calibrated interaction for \emph{every} choice of the two initial share sizes and the transmitted block length.

\paragraph{Relation to earlier results.}
The local representation and the instrument constructions used in Section~\ref{sec:pair} come from \cite{qr11,qr21}. Earlier work established the finite-rate dichotomy under reversible triple dynamics and forward dynamics at all widths, constructed unassisted matching codes and showed that a single transmitted site can carry arbitrarily many messages as the prior shares grow \cite[69.83, 69.87--69.93 and Sec.~69.66]{unified}. It also combined compatible edge labels with ordinary words and distinguished physical routing from the transfer of visible data \cite[69.104, 69.285]{unified}. We address three further questions.

\begin{enumerate}
\item How much dynamics on larger systems is needed? Sections~\ref{sec:control} and~\ref{sec:trial} use the semigroup law only on pairs and triples. The return condition concerns all three pair reductions at common times. The alternative criterion of \cite[69.99--69.104]{unified} uses less marginal information and assumes forward semigroups at every width. We claim no ordering of the two criteria.
\item What is the sharp finite-resource guarantee? Sections~\ref{sec:code} and~\ref{sec:sharp} give a single shared state supporting all admissible link patterns and the full dense-coding alphabet simultaneously. A converse in coloured matching theories proves sharpness even for adaptive encoders. The pattern count for one colour is a restricted Bell number \cite{jung}. The operational issue is whether it multiplies the entire visible alphabet.
\item What if the return condition fails? Overlapping erasures gave finite rates in the matching model of \cite[Proposition~69.94]{unified}. Section~\ref{sec:limits} and Appendix~\ref{app:clock} determine the leading small-loss constants for a partial-swap version with label-independent quantum instruments. The converse charges each unknown edge at most once. The model of \cite[Theorem~69.95]{unified} gives each pair its own factor and has a different small-loss scaling.
\end{enumerate}

\section{Operational assumptions and statements}\label{sec:setting}
We use the conventions of \cite[Section~2]{qr21}. We call a copy of an elementary system $A$ a site and consider finite lists of sites. Each list has a proper state cone in a finite-dimensional real vector space $V_n$, a unique deterministic effect $u_n$ and a compact base of normalized states. All normalized states are available preparations. Effects separate states. An instrument is an allowed finite test whose branches are linear and positive with every idle reference, with the sum a deterministic channel. Branch mass is outcome probability. We allow the trivial system, independent preparation, routing by permutations, discard, finite classical randomization, conditioning and coarse-graining. Some system has two perfectly distinguishable states. Sequential and parallel composition are bilinear on events and obey interchange. Independent probabilities multiply and so do deterministic effects. Equality of events includes every untouched reference. We impose no requirement that every positive functional be measurable.

Write $V=V_1$, $u=u_1$, $\dim V>1$. Let $i_n:V^{\otimes n}\to V_n$ insert independent states, and $\pi_n:V_n\to V^{\otimes n}$ record the statistics of products of single-site effects. We call these the visible data. These real maps are well defined by conditioning with the other settings or outcomes fixed. Separation and independence give $\pi_n i_n=I$. Local tomography, denoted by $\LT$, means $\ker\pi_n=0$ for every $n$. All assertions concern these lists, or their factors by independent padding and discard.

\paragraph{The contact.}
The contact is a family of actual two-site channels $T_t$, $t\ge0$. Its isolated maps form a continuous semigroup from identity, each mapping the normalized pair base onto itself. Write $L$ for its generator. Its placements on the full triple form continuous forward semigroups from identity. The forward assumption consists of these dynamical requirements and the following two calibration tests.
\begin{enumerate}
\item On $\ker u$ the two families of slopes
\[
 x\mapsto(\id\otimes u)\pi_2 L i_2(x\otimes p),\qquad
 x\mapsto(u\otimes\id)\pi_2 L i_2(p\otimes x)
\]
as $p$ ranges over normalized settings have no common proper nonzero real invariant subspace. At least one family varies.
\item The function $\ell(t)=\log|\det(\pi_2 T_t i_2)|$ satisfies $\ell''(0)\ge0$. Equivalently use the product probability table in bases of preparations and effects, dividing the determinant by its initial value.
\end{enumerate}
At larger widths the same devices have their physical extensions. No continuity, semigroup law or surjectivity is imposed on those extensions.

\paragraph{Elementary readout.}
Circuits using the contact, permutations, independent one-site auxiliaries, operations with at most one input and one output site, discard, classical control and local final readings separate states on every finite list. The separating circuit may depend on the pair of states. No analogous generation assumption is made on the sources. This is a restriction on a sufficient collection of detectors. The decoding games allow all devices of the theory.

\paragraph{Return of pair marginals.}
For the placed contact on sites $1,2$ of a triple, require times $t_k\to\infty$ such that, writing $\Delta_e$ for reduction to the indicated pair,
\begin{equation}\label{eq:return}
 \Delta_e T_{t_k}^{[3]}\ \longrightarrow\ \Delta_e
 \qquad(e=12,13,23).
\end{equation}
Relabelling gives the other orders. The times are common to the three reductions. Surjectivity on the triple base at every time suffices by compact recurrence. Indeed the linear automorphisms of a compact spanning base form a compact group, since the matrices and their inverses are bounded. We need only \eqref{eq:return}. No inverse device is assumed.

\paragraph{Communication and closure.}
Fix a theory $\mathcal T$ and integers $a,s\ge0$, $b,M\ge1$. Before the uniform message $X\in\{1,\ldots,M\}$ is drawn, the parties may sample a finite-valued shared classical seed $Z$ and prepare a state $\omega^z_{LR}$ on $a$ sender sites and $s$ receiver sites. The entire initial resource is independent of the message. Equivalently, for every $x$ and every seed of positive probability,
\[
 p(z\mid X=x)=p(z),\qquad
 \omega_{LR\mid X=x,Z=z}=\omega^z_{LR}.
\]
Private auxiliaries supply no further shared resource. Conditional on the seed they are prepared independently across laboratories and independently of the prior state. The sender encodes $x$ by a channel with precisely $b$ output sites and sends them all. There is no feedback, side message or postselection. The receiver produces one guess $\widehat X$. Both parties may use the seed and arbitrary local processing. Interchange and absence of feedback allow us to defer receiver operations until arrival and include private receiver auxiliaries in the guessing measurement.

Suppressing $\mathcal T$ where unambiguous, put
\[
 S^{\mathcal T}_{b;a,s}(M)=\sup\sum_{x=1}^M\Pr(\widehat X=x\mid X=x).
\]
The supremum is over the shared resource, encoding channels and decoder subject to the site counts. Dividing by $M$ gives the supremum of the mean success probability. A readable alphabet of size $M$ means $S_{b;a,s}(M)=M$. Equivalently, for every $\varepsilon>0$ one finite protocol has error at most $\varepsilon$ on \emph{each} message. Indeed each error is at most the sum of the errors. For fixed $b,s$ the score is bounded independently of $M$. Fix the seed. In a basis of normalized inputs to the receiver all state coefficients are bounded by some $K$. The guess probabilities on each basis state sum to one, giving the bound $K\dim V_{b+s}$. Averaging over seeds preserves it.

We take suprema over actual finite circuits. Normalized closure means simultaneous limits of all branches with their original probabilities on each prescribed finite list of reference sizes. At each step one instrument approximates all branches on all prescribed references. No branch is rescaled. Such limits give lower bounds on these suprema. A finite decision tree on a fixed code can be approximated in its entirety. Compactness follows by testing positive branches of mass at most one on a spanning list of normalized inputs. A fixed tuple of limits extends to any larger finite list along a common subsequence, possibly nonuniquely on the additional components.

Write $C$ for the supremum of $\liminf_{b\to\infty} b^{-1}\log_2 M_b$ over sequences of protocols with $a=s=0$ and mean error tending to zero. Define $C_{\sh}$ similarly, allowing arbitrary finite $a,s$ at each $b$. The rates count bits per transmitted site. No bound is imposed on local circuit size.

\paragraph{Counting patterns.}
For $c\ge1$ let $N_b(c)$ count partial matchings of $b$ labelled vertices with $c$ possible colours on each edge. Set $t=\min(a,s)$ and $k=\min(b,t)$. Define
\begin{align}
 N_b(c)&=\sum_{j=0}^{\lfloor b/2\rfloor}\frac{b!\,c^j}{(b-2j)!\,2^j j!},\quad N_0(c)=1,\label{eq:N}\\
 F_{b,t}(c)&=\sum_{j=0}^{k}\binom bj(t)_j N_{b-j}(c),\quad
 (t)_j=\frac{t!}{(t-j)!}.\label{eq:F}
\end{align}
Call the $t$ designated receiver sites the \emph{bank}. A term with index $j$ selects $j$ arriving positions and links them to distinct bank sites. The remaining positions carry a coloured matching. The bank links have no colour choice. For $c=1$, the bank sites are precisely the $t$ distinguished elements that must belong to distinct blocks in a partition into singletons and pairs. Thus $F_{b,t}(1)=T_t(b)$ in the notation of \cite[Sec.~3, Theorems~3.1--3.2]{jung}. In general,
\[
  \sum_{b\ge0} F_{b,t}(c)\frac{z^b}{b!}=(1+z)^t\exp(z+cz^2/2),
\]
by the binomial convolution in \eqref{eq:F}.

\begin{theorem}[Finite capacity and a sharp finite alphabet]\label{th:main}
Impose the forward and elementary readout assumptions. The single site has trace coordinates $V=\Herm_d(\C)$, $d\ge2$. If $\LT$ fails, it fails already on a pair, and
\begin{equation}\label{eq:dim}
                \dim V_n\ \ge\ d^{2n}N_n(1) \qquad(n\ge1).
\end{equation}
Assume in addition \eqref{eq:return}. For all $b,a,s,M$ the following hold.
\begin{enumerate}
\item Under $\LT$,
\[
       S_{b;a,s}(M)=\min\{M,d^{b+k}\}.
\]
\item If $\LT$ fails, then
\begin{equation}\label{eq:sharp}
 S_{b;a,s}(M)\ \ge\ \min\{M,d^{b+k}F_{b,t}(1)\}.
\end{equation}
For every $d$ a single theory attains equality in both \eqref{eq:dim} and \eqref{eq:sharp} simultaneously for all parameters.
\end{enumerate}
In particular,
\begin{equation}\label{eq:rate}
 \LT\quad\Longleftrightarrow\quad C<\infty
 \quad\Longleftrightarrow\quad C_{\sh}<\infty.
\end{equation}
The finite values are $\log_2 d$ and $2\log_2 d$.
\end{theorem}

For fixed $d$, let $\mathcal C_d^-$ denote the theories satisfying the full hypotheses of Theorem~\ref{th:main}, including \eqref{eq:return}, in which $\LT$ fails. Equivalently, the sharpness assertion for communication is
\[
 \min_{\mathcal T\in\mathcal C_d^-}S^{\mathcal T}_{b;a,s}(M)
   =\min\{M,d^{b+k}F_{b,t}(1)\}.
\]
The shared state is optimized \emph{within} each theory. With $a=s=b=1$ and $d=2$, the supremum of the mean success probability for five equiprobable messages is $4/5$ under $\LT$ and $1$ otherwise, recovering the test of \cite[Theorem~69.87]{unified}. A prescribed independent blank pair would give only $2/5$ in ordinary quantum theory.

When $\LT$ fails, the proof specifies integers $r\ge c\ge1$ in \eqref{eq:defrc}. The dimension bound improves to $d^{2n}N_n(r)$ and the readable alphabet to $d^{b+k}F_{b,t}(c)$. The integer $r$ counts linearly independent directions, whereas $c$ counts colours that can be decoded together. Theorem~\ref{th:sharp} gives models with $r=c$ for every $c$. For $b=1$ and $t\ge1$, even the universal one-colour guarantee $(t+1)d^2$ grows without bound with $t$. The unassisted conclusion in \eqref{eq:rate} needs no such growth of a prior resource.

The dimension bound uses no return. The return condition will allow a single measurement to decode the matching. Proposition~\ref{prop:clock} separates these statements by keeping both the dimension and the $2d^2$ one-pair alphabet while making both rates finite.

\section{What can be inferred from a pair?}\label{sec:pair}

\subsection{Input from the local theory}
Put $D=d^2$. The forward assumption is the hypothesis $\mathsf F_3$ of \cite{qr21}, including its isolated calibration tests. We state the local results we use, specifying the simultaneous extensions needed for the proof.

\begin{inputresult}[Local structure and operations under the forward assumption]\label{in:local}
The following conclusions hold in the same one-site coordinates.

\begin{enumerate}
\item By \cite[Theorem~1]{qr21} the single-site cone is the complex positive matrix cone with trace normalization. In the ordinary tensor orientation $\pi_n$ sends states to density matrices and $i_n$ inserts every density matrix as a state. At a cut between an arbitrary system $F$ and $m$ sites use the maps $i_{F,m},\pi_{F,m}$ keeping \emph{all} $F$ coordinates and the $m$ elementary factors. For every quantum instrument $(\Phi_j)$, i.e.\ completely positive maps with trace-preserving sum, the branches
\begin{equation}\label{eq:J}
 J_F(\Phi_j)=i_{F,m'}(\id_{V_F}\otimes\Phi_j)\pi_{F,m}
\end{equation}
are jointly in normalized closure from $m$ to $m'$ sites, simultaneously at any prescribed finite set of reference widths. Write $P_m=J(\id_m)$. This projection is the product of the individual site projections. Also, $\pi_{m'}T_j i_m$ form a quantum instrument for every physical instrument $(T_j)$.

\item By \cite[Lemmas~2 and 3]{qr21}, for a real space $M_2$, $o\in M_2$, $v\in M_2^*$ and $v(o)=1$,
\begin{equation}\label{eq:record}
 V_2=\Herm_D(\C)\otimes M_2,\qquad i_2(X)=X\otimes o,\qquad
 \pi_2=\id\otimes v .
\end{equation}
We call $h(z)=(\Tr\otimes\id)z$ the pair record. This is a linear coordinate. It need not be a state of a separate system. For any product of two pure projectors $p$, the states above $p$ are exactly $p\otimes h$ with $h$ in a fixed compact spanning set $\HH\subset M_2$, $v(h)=1$. Local congruences act with identity on $M_2$ in the closure of commonly rescaled events. For Hermitian $G$ and $v(c_0)=0$,
\begin{equation}\label{eq:Li}
 L i_2(X)=-i[G,X]\otimes o+X\otimes c_0 .
\end{equation}

\item We use the probe calculation of \cite[Lemma~4 and proof of Theorem~5]{qr21} with at most two old sites. With a fresh probe, repeatedly projecting the probe alone between short contacts gives, on the inserted space, the visible unitary $e^{-itH}$ on the selected site and probe, together with $e^{tB}$ on the old record, $t\ge0$. Here $H$ has a nonzero interaction part, and $B$ can depend on the old site and port order. The generator after supplying a fixed probe setting and discarding the outgoing probe is $Z=X^{\rm vis}+I\otimes B$, where $X$ is a one-site Hamiltonian commutator. Its Euler flow $e^{tZ}$ is available for $t\ge0$. In particular, $e^{tB}$ fixes $o$ and preserves $v$.

The same proof gives a fixed finite word of limiting pulses, old Euler instructions and fresh rotations exchanging the two \emph{visible} matrices. On the inserted space its record action is a product of the factors $e^{tB}$. This word is simultaneous with and without a second old site. These facts use only the pair and triple for differentiation. Physical approximants can involve more systems.
\end{enumerate}
\end{inputresult}

\paragraph{Dependencies.}
The representation used in \cite{qr21} comes from \cite[Theorems~1, 8 and 10]{qr11}. The probe calculation in \cite[Lemma~4]{qr21} also uses \cite[Lemma~4 and Eq.~(20)]{qr11}. These give the rescaled one-site rows and second-order agreement with the Hamiltonian comparison at product probability zeros. For the last part of Input~\ref{in:local} we use the forward part of the proof of \cite[Theorem~5, pp.~9--10]{qr21} at old width $N=2$, through the construction of the finite exchange word. The step that removes its record action under our return condition is proved separately in Lemma~\ref{lem:clean}. No representation of the full triple is required.

We use ordered pair records. Reversing a pair acts by the visible interchange times a fixed linear involution on $M_2$ fixing $o$. Indeed, on $p\otimes h$ with $p$ a pure product and $h\in\HH$, the visible matrix after reversal is the reversed $p$. Undo the visible interchange in coordinates and contract the record with any row. For fixed $h$ the resulting linear map on $\Herm_D(\C)$ has every such $p$ as an eigenvector. Its eigenvalue is continuous on this connected set and has finite range, hence is constant. These $p$ span, as do the $h$, proving the assertion. In particular an unchanged record in one order is unchanged in the other.

\begin{lemma}[Visible pair filters]\label{lem:filters}
Under the forward assumption, every map $\Ad_g\otimes I_{M_2}$, $\Ad_g(X)=gXg^*$, $g\in\mat_D(\C)$, is a limit of positive multiples of events on the isolated pair.
\end{lemma}
\begin{proof}
We include the pair argument of \cite[69.83]{unified} to keep track of width and normalization. Insert a separate fresh probe for each of the two sites. Use the preceding compressed pulse for time $t$ on each site with its own probe. On $V_2\otimes V^{\otimes 2}$ their visible actions are the two indicated Hamiltonian gates and the product of their record maps tends to the identity as $t\downarrow0$. For each pulse this follows by taking the other probe independent first, then extending linearly. For fixed $t$ first extend the limiting circuits simultaneously to all widths used in this experiment by compactness. Interchange fixes the pulse on independent spectator inputs. Linearity fixes it on the entire inserted span, even when the probe is correlated. Only the two old sites and one probe enter the derivative calculation.

Choose the probe bases so that both off-diagonal amplitudes
\[
 K=-i(I\otimes\langle1|)H(I\otimes|0\rangle),\qquad K'
\]
are nonscalar, with $K'$ denoting the corresponding block on the other site. Otherwise all off-diagonal blocks in every basis would be scalar. Superpositions show that the diagonal differences would also be scalar, excluding an interaction. Supply $|00\rangle$ and use the joint probe bra $(t^2\langle00|+\lambda\langle11|)/(1+|\lambda|)$ via \eqref{eq:J}, for any complex $\lambda$ and $0<t\le1$. Its visible Kraus matrix is
\[
 \frac{t^2}{1+|\lambda|}\big(I+\lambda K\otimes K'+O(t)\big).
\]
Choose actual event errors $o(t^4)$ before multiplying by $(1+|\lambda|)^2/t^4$. This gives the congruence by $I+\lambda K\otimes K'$ with identity on records. Small steps and powers give $\exp(zK\otimes K')$ as a congruence matrix for every $z\in\C$.

The invertible matrices whose congruences and inverse congruences with unchanged record belong to this closed cone form a closed subgroup of $\mathrm{GL}_D(\C)$. Its real Lie algebra contains the local complex matrix algebras and both $K\otimes K'$ and $iK\otimes K'$. Subtract the scalar and local terms. The conjugates of the remaining tensor span $\mathfrak{sl}_d(\C)\otimes\mathfrak{sl}_d(\C)$ over $\C$, by simplicity on each factor and the two independent local actions. We have both real and imaginary multiples. This gives the full Lie algebra, hence the full connected group. Take limits to include singular matrices.
\end{proof}

The lemma concerns the order on states. Its rescaling argument supplies no normalized decoder. In particular each diagonal visible block of a positive vector belongs to the pointed cone generated by $\HH$, by a rank-one visible compression onto a product ray.

\subsection{A quotient detected by the interaction}
Fix one order of the two sites. Work on the complexification of \eqref{eq:record}, and write $\lambda_H X=HX$, $\mu_H X=XH$. Let $\kk$ be the real Lie algebra generated by $L$ and all purely visible unitary generators. It lies in the Lie algebra of the compact group of normalized pair-base automorphisms by Lemma~\ref{lem:filters}.

\begin{proposition}[The ordered pair]\label{prop:quotient}
There are a finite matrix algebra $\A=\bigoplus_\nu\mat_{q_\nu}(\C)$ and a real map $\rho:M_2\to\A_{\sa}$ such that $\Pi=\id\otimes\rho$ maps the state cone \emph{onto} the direct sum of positive matrix cones of orders $Dq_\nu$. With the sum of ordinary traces,
\[
 \Tr\rho(h)=v(h),\qquad \sigma=\rho(o)\ge0,\qquad
 \sum_\nu q_\nu^2\le\dim M_2 .
\]
For every traceless Hermitian $H$ and $S\in\A_{\sa}$, $\kk$ contains a generator $\Dm_{H,S}$ inducing the commutator with $-iH\otimes S$ on the quotient. The contact induces
\begin{equation}\label{eq:ham}
 \Pi L z=-i\left[G\otimes1+I_D\otimes K+\sum_j F_j\otimes B_j,\ \Pi z\right],
 \qquad B_j\sigma=\sigma B_j=0,
\end{equation}
where the $F_j$ form a real basis of the traceless Hermitian $D\times D$ matrices, $G$ is as in \eqref{eq:Li}, and $K,B_j$ are self-adjoint in $\A$.
\end{proposition}

\begin{proof}
\emph{Excluding mixed left and right actions.}
Let $\Gg$ be the Lie algebra of all linear automorphisms of the pair cone, including those that change mass. By Lemma~\ref{lem:filters}, differentiating visible congruences gives the two independent traceless left and right actions in $\Gg_\C$. Under brackets with these actions the visible endomorphisms split as
\[
 \C I,\qquad \lambda_{\mathfrak{sl}_D},\qquad
 \mu_{\mathfrak{sl}_D},\qquad \lambda_{\mathfrak{sl}_D}\mu_{\mathfrak{sl}_D}.
\]
These are inequivalent simple modules by the scalar and adjoint splitting on each side. Complete reducibility and Schur's lemma \cite{fh} therefore give each occurring module tensored with a coefficient space in $\operatorname{End}((M_2)_\C)$.

For $h\in\HH$ the $22$ block of a two-sided cone motion starting at $E_{11}\otimes h$ belongs to a pointed cone and starts at zero. Its derivative vanishes. Use a product basis for the visible matrix units $E_{ij}$. Spanning and complexification extend this vanishing to all generators and all $h$. The last module with any coefficient $T\ne0$ would include $\lambda_{E_{21}}\mu_{E_{12}}\otimes T$, a contradiction. Bracketing the independent left and right terms shows that every left coefficient commutes with every right coefficient.

\emph{Coefficient algebra.}
Restrict to $\kk$. Under the visible special unitary group the scalar part consists of terms $I\otimes D_0$. The remaining generators are spanned by
\[
 \Dm_{H,S}=-i\lambda_H\otimes S+i\mu_H\otimes\overline S,
 \qquad H=H^*,\quad\Tr H=0,\qquad S\in\Sch .
\]
The bar is conjugation in the real form $M_2$. Preservation of the real form on visible matrices pairs the coefficients in this way. The traceless Hermitian module is absolutely irreducible because its complexification is adjoint. Thus the same real coefficient space $\Sch$ occurs for every $H$, and $I\in\Sch$. Preservation of mass gives $vS=v\overline S$ and $vD_0=0$.

Since $D=d^2\ge4$, the diagonal matrix below exists and its square has nonzero traceless part. Average a Hermitian metric over the compact base group on the complexified pair space. Its restriction to $E_{12}\otimes (M_2)_\C$ makes each $S$ self-adjoint, since for $H=\operatorname{diag}(1,0,-1,0,\ldots)$ the restriction of $\Dm_{H,S}$ is $-iS$. Bracketing two such generators with the same $H$ gives $-i[S,T]\in\Sch$ from the nonzero traceless part of $H^2$. With anticommuting Pauli matrices, extended by zero on the other coordinates, the coefficient is instead a nonzero multiple of $ST+TS$. Cross terms vanish by the left-right commutation already proved. Hence $\A=\Sch+i\Sch$ is a finite-dimensional unital $*$-algebra and $\Sch=\A_{\sa}$. Use its matrix block decomposition, counting each simple summand once.

\emph{The trace representation.}
For $a\in\A$ put $\widehat a=\overline{a^\dagger}$ where $\dagger$ is the adjoint for the averaged metric and the bar denotes the original real structure. This defines a commuting right action with $v\widehat a=va$. Define $\rho$ by the nondegenerate trace pairing
\[
 \Tr(a\rho(h))=v a h .
\]
For real $h$ the pairing with self-adjoint $a$ is real. For every $c\in\A$, commutation and cyclicity give $vca\widehat b h=v\widehat b ca h=vbca h=\Tr(ca\rho(h)b)$. Thus $\rho(a\widehat b h)=a\rho(h)b$. In particular the generators $\Dm_{H,S}$ descend as claimed.

For the scalar component $I\otimes D_0$ of $L$, brackets give $[D_0,S]\in\Sch$. Hence $[D_0,\cdot]$ is a $*$-derivation on $\A$. It vanishes on central projections and equals $[-iK,\cdot]$ on each block for some Hermitian $K$. Indeed the implementer of a derivation $\delta$ on matrix units is $\sum_l\delta(E_{l1})E_{1l}$, whose Hermitian part is central for a $*$-derivation. Since $vD_0=0$, trace pairing gives $\rho(D_0h)=-i[K,\rho(h)]$. In
$L=I\otimes D_0+\sum_j\Dm_{F_j,S_j}$ compare independent left and right coefficients in \eqref{eq:Li}. Taking $G=\sum_j g_j F_j$ up to a scalar gives $S_jo=\overline S_j o=g_j o$. Set $B_j=S_j-g_j1$ to get \eqref{eq:ham}.

\emph{No missing block.}
If $S\in\Sch$ and $vS=0$, then $\pi_2\Dm_{H,S}=0$. Thus $e^{t\Dm_{H,S}}(E_{11}\otimes h)$ has constant visible product ray $E_{11}$ for every $h\in\HH$. By \eqref{eq:record} and the pure-marginal conclusion its $21$ block vanishes. With $H=E_{12}+E_{21}$ the derivative there is $-iSh$. Hence $S=0$ by spanning. The dual of $\rho$ is injective, so $\rho$ is linearly onto.

\emph{Order and exact range.}
On the quotient the flows just found generate independent special unitary conjugations on every block. Indeed the traceless visible factors with arbitrary self-adjoint block coefficients are available. Bracketing two with the same visible factor and subtracting the traceless visible part gives $I_D\otimes i[S,T]$ up to a scalar. Such commutators span the missing traceless block directions. These statements use only intertwining. The flows lift to cone automorphisms on the original pair.

Put $P_0=E_{11}\otimes1$. Products $P_0 U P_0 V$ with the indicated block unitaries can select a rank-one partial isometry from any unit vector in one chosen block, vanishing in all others. In that block keep one basis vector of $\im P_0$ fixed and move the remaining ones into the complement by $U$. In every other block move them all into the complement. There is room since $D\ge2$. Use $V$ to select the input and adjust irrelevant phases for the determinants. The congruence lifts by the preceding paragraph and Lemma~\ref{lem:filters}. Its mass on any positive $z$ equals the selected quadratic form of $\Pi z$. This proves positivity. Linear surjectivity implies that each block occurs on some positive input. The partial isometries, rotations and positive scaling now produce every positive ray of rank one. Addition gives cone surjectivity, and the dimension bound follows.
\end{proof}

\subsection{From a missing direction to a dimension bound}
Say that the contact detects a hidden distinction if
\begin{equation}\label{eq:leak}
                   \pi_2 L(\ker\pi_2)\ne0 .
\end{equation}
This is a condition on the isolated pair. If it fails, $\pi_2 L=(\pi_2 L i_2)\pi_2$, so by exponentiation the pullback of a product row through the contact is in the span of product rows. Relabelling gives the other port order. With additional sites present, condition first on their product outcomes. This proves the same pullback assertion at every width. It also holds for each one-site branch, independent insertion, permutation and discard. Pull back each complete classical history of an elementary detector and sum. Under elementary readout, failure of \eqref{eq:leak} therefore implies $\LT$. Conversely $\LT$ precludes \eqref{eq:leak}. This is the only use of elementary readout in proving the dichotomy.

Assume \eqref{eq:leak}. At least one $B_j$ is nonzero, since otherwise tracing the algebra in \eqref{eq:ham} would give the excluded factorization. Write $P=\supp\sigma$ with ranks $s_\nu$ in its blocks and put
\begin{equation}\label{eq:defrc}
     c=\sum_\nu(q_\nu-s_\nu),\qquad r=\sum_\nu(q_\nu^2-s_\nu^2).
\end{equation}
Then $r\ge c\ge1$ by $B_j\sigma=0$. Choose mutually orthogonal rank-one projections $p_1,\ldots,p_c$ in the complement of $P$. For $\alpha=|0\rangle\langle0|$, $p_*=\alpha\otimes\alpha$ and $w=p_*\otimes o$, Proposition~\ref{prop:quotient} gives states
\begin{equation}\label{eq:marks}
 z_l=p_*\otimes h_l,\qquad \rho(h_l)=p_l,\qquad 1\le l\le c .
\end{equation}
Indeed a lift of $p_*\otimes p_l$ has unit mass and visible matrix $p_*$ and hence this form. We call these states marks. Their endpoints have the same one-site state as those of $w$.

\begin{proposition}[Dimension without return]\label{prop:rank}
Under the forward assumption and \eqref{eq:leak},
\[
                   \dim V_n\ge d^{2n}N_n(r).
\]
\end{proposition}
\begin{proof}
Choose $d^2$ normalized states $x_i$ forming a one-site basis, with dual rows $f_i$. Choose normalized positives $\tau_l$ in $\A$ forming a basis modulo $P\A_{\sa}P$ and let $b_l$ be the associated quotient dual rows. There are $r$ such positives because the positive cone spans. For each matching with $r$ edge colours and each assignment of basis indices to the vertices, put $x_i$ at an unmatched vertex and on a coloured edge use a lift of $x_i\otimes x_j\otimes\tau_l$ through $\Pi$. Combine the blocks independently in site order.

Test a proposed matching and proposed indices by the product of the signed rows $f_i$ on singletons and $(f_i\otimes f_j\otimes b_l)\Pi$ on edges. These are linear functionals only. They have well-defined products since physical outcomes span and conditioning determines their extended actions. On any nonedge the actual marginal is the independent pair, so its image is $x_i\otimes x_j\otimes\sigma$ for the actual vertex indices. Conditioning on any physical destructive outcome on the complement gives a positive substate dominated by that marginal. Its image is therefore supported on $I_D\otimes P$ and is killed by the proposed edge row. This vanishing extends to signed rows on the complement by linearity.

A nonzero entry thus requires every proposed edge to be present. At equal edge count the matrix is the identity by the dual bases and independence. Ordering by edge count makes the full evaluation matrix triangular with unit diagonal. This gives the claimed number of independent vectors without using a matrix representation for $V_n$ above the pair.
\end{proof}

In particular $\liminf_n \log(\dim V_n)/(n\log n)<1/2$ suffices for local tomography under the forward and readout assumptions, by keeping the matchings of maximum size in \eqref{eq:N}. A dimension bound alone does not supply a measurement reading that many labels.

\section{Visible control that preserves pair records}\label{sec:control}
We now impose \eqref{eq:return}. The rest of the positive construction, like Proposition~\ref{prop:rank}, applies under the local condition \eqref{eq:leak} even without elementary readout.

\begin{lemma}[A visible exchange through two old sites]\label{lem:clean}
A visible exchange with a fresh site can be implemented in normalized closure simultaneously on one old site and on that site with one idle old site. On the inserted span it acts as the visible swap and leaves the old record unchanged. The input and output of the fresh site may both be projected. In particular, any one-site quantum instrument can act on the old site with identity on the old record, simultaneously with and without a second old site.
\end{lemma}
\begin{proof}
After a subsequence along \eqref{eq:return}, let $R_3$ be the limiting triple channel. Its isolated pair counterpart is identity by padding and discard. Write $L_3$ for the placed generator. For every real $s$, $e^{sL_3}R_3$ is in simultaneous normalized closure with $e^{sL}$ on the pair, by using times $t_k+s$. Moreover $R_3$ commutes with $L_3$. For any reduction $\Delta$ to two old sites, $\Delta R_3=\Delta$. In particular $\Delta L_3R_3=\Delta R_3L_3=\Delta L_3$. Thus inserting an independent probe in state $p$ by $\iota_p$ gives
\[
 \Delta e^{sL_3}R_3\iota_p=I+s\,\Delta L_3\iota_p+O(s^2).
\]
Use the relevant port order and trace out the probe. Euler products give both signs of the old flow $e^{sZ}$, simultaneously with the isolated action. In particular the factors $e^{sB}$ of Section~\ref{sec:pair} act by automorphisms of $\HH$, since the visible Euler action is a local unitary. They belong to a compact group because $\HH$ is compact and spans.

Apply the exchange word of Section~\ref{sec:pair} twice, in the same order, with an arbitrary one-site quantum instrument on the fresh site between the passes. On returning the output to the old site and discarding the fresh site this implements the desired visible instrument with a common record matrix $C_0^2$, where $C_0$ is the record factor of one exchange. This is the two-pass calculation of \cite[Theorem~5]{qr21}. Take the finite tuple of these actions for both positions of the old site, including its isolated action. Compact recurrence in the product group gives a common sequence $m_j\to\infty$ with $(C_0^2)^{m_j}\to I$ in each component. Append $m_j-1$ identity requests to realize the chosen one-site instrument with unchanged record through two old sites. In particular every local visible unitary is now available in this form.

For each factor $e^{sB}$ the negative Euler flow followed by cancellation of its visible rotation therefore supplies $e^{-sB}$ with visible identity. Reverse the order of the factors to cancel $C_0$ after a single exchange. These corrections extend across the independent fresh input by linearity on the inserted span. Use $P_1$ at the fresh port to enforce that span. This proves the assertion without extracting a square root of a recurrent operation.
\end{proof}

\begin{lemma}[Control on a finite list]\label{lem:buffer}
Fix any subset of $m$ active old sites and any finite reference cutoff. Each quantum instrument $\Phi$ with $m$ input and $m$ output sites admits a simultaneous implementation $C_\Phi$ in normalized closure with the following properties.
\begin{enumerate}
\item Its visible action on the whole list, branch by branch, is $\Phi$ on the selected factors with identity on the others.
\item After forgetting the outcome, the record $h$ of every old pair is unchanged. For $\Phi=\id$, every full pair marginal is unchanged.
\item The family can be chosen linearly in the visible operations at fixed type. For $m=2$, if the active pair of $z$ has pure visible marginal $q$, $C_{\Ad_U}z=C_{\id}z$ on the entire extension whenever $UqU^*=q$.
\end{enumerate}
\end{lemma}
\begin{proof}
For each active site append a fresh blank and exchange its visible data with the blank by Lemma~\ref{lem:clean}. Project each fresh output. By interchange with the other single-site exchanges these projections can all be placed at the end of extraction. Between this extraction and a second pass of the same exchanges, use $J(\Phi)$ on the fresh list. Finally discard it. Fix common extensions of the extraction and return circuits by subsequences \emph{before} choosing $\Phi$. Include all required internal widths. The middle step is specified on the full cut by \eqref{eq:J}. Each composition is a limit of actual instruments with the original branch weights.

For the visible action, a product row pulled back through a single extraction is computed by conditioning first on all other sites. On the isolated input it simply transfers the visible matrix to the fresh port and sets the old visible matrix to the blank. After extraction the state is in the inserted span $V_{\rm old}\otimes V^{\otimes m}$, identified by the cut maps. The middle step acts there by the prescribed quantum operation. For the return expand in independent fresh settings and use the same conditioning argument. This proves the first assertion on arbitrary inputs, including those with additional records.

Fix an old pair $e$. During extraction all operations outside its sites may be discarded when computing its reduced state, by causality. For the selected endpoints in $e$, apply Lemma~\ref{lem:clean} with the other endpoint as the second old site. The visible swaps act on the whole inserted span with identity on $M_2$, so tracing the visible factors leaves the record of $e$ unchanged. The middle operation, summed over outcomes, preserves the full old marginal. During return keep just $e$ and its corresponding fresh ports. Their state is still in the inserted span at that cut, possibly correlated. The same swap calculation followed by visible trace and fresh discard gives the original record. For the identity request the middle projection factors by site. The full circuit then consists of disjoint one-site round trips, each identity on every pair containing that site. This proves the second assertion.

For the last assertion take $m=2$. The two extracted fresh sites have visible marginal $q$ and lie in the inserted span relative to all old sites, including the reference. On conditioning by any physical old row the visible substate is dominated by $q$, so it is a multiple of $q$. The old effect rows span the full old dual. Thus the full inserted state factors as $z'\otimes q$. Any $U$ fixing $q$ has exactly the same effect there as the identity. Linearity follows from the fixed extraction and return and \eqref{eq:J}.
\end{proof}

The record assertion is nonselective. If the visible outcome is certain on the code input, all other positive branches have mass zero and vanish. In that case the assertion holds for the observed branch itself.

\section{Testing an edge without losing its partners}\label{sec:trial}
A visible gate on an isolated pair can have many different extensions to a triple. We first project onto a common image while preserving all pair marginals. On this image we construct a pulse that fixes every projected test state for which the candidate edge is absent or has the wrong colour.

\begin{lemma}[A simultaneous Lie action]\label{lem:lift}
For a selected pair, simultaneously on the pair and beside one spectator, there is an idempotent channel $E$ in normalized closure fixing every pair marginal. On its image there is a compact group of normalized operations in closure, with identity $E$ on that image. Its Lie algebra projects onto a Lie algebra containing $\kk$ on the isolated pair. Moreover the visible generator $-i[D_0,\cdot]\otimes I_{M_2}$ for any Hermitian $D_0$ has a lift $X$ which annihilates every state on the image with pure visible pair marginal $q$ commuting with $D_0$.
\end{lemma}
\begin{proof}
Use the simultaneous pair and triple tuple. Put $P=(I,R_3)$ as in Lemma~\ref{lem:clean}, and write $C_U$ for $C_{\Ad_U}$ of Lemma~\ref{lem:buffer}, $C_I$ for the identity request. On the isolated pair $C_U$ is exactly $\Ad_U\otimes I_{M_2}$ by the two passes on the inserted span. Set $W=C_I P$. It is identity on the pair and fixes all three pair marginals. Its powers are bounded. Choose $k_j\to\infty$ returning all peripheral eigenvalues simultaneously to one and write
\[
   E=\lim_j W^{k_j},\qquad F=\lim_j W^{k_j-1}.
\]
There are no peripheral Jordan blocks and all other components decay. Thus $E^2=E$, $FW=WF=E$ and $EF=FE=F$. Both limits preserve the pair marginals.

Write $\mathcal L=(L,L_3)$. On $\im E$ use the two curves
\begin{equation}\label{eq:curves}
 E F C_{\exp(-isD_0)} P E,\qquad E F C_I e^{s\mathcal L}P E .
\end{equation}
They are channels in normalized closure for either sign of $s$ and equal the identity there at zero. They are differentiable by the linear realization in Lemma~\ref{lem:buffer} and the semigroup law. The product of $m$ copies evaluated at $s/m$ tends to the exponential of $s$ times the derivative, by the finite-dimensional product formula. Both signs preserve the normalized bases on the images, which are compact and spanning there. The group closure of these flows is compact. The isolated derivatives are the visible generators and $L$, so Lie words in them all have simultaneous lifts. Each group operation is implemented after $E$ by taking limits of words.

If $z=Ez$ has the stated marginal $q$, then $Pz$ has the same pair marginal. Lemma~\ref{lem:buffer}(3) makes the first curve constant on $z$. Its derivative $X$ kills $z$. No assertion about a tensor decomposition of the triple has been used.
\end{proof}

\begin{lemma}[A negative trial preserves all pairs]\label{lem:negative}
For each $l$ there is a binary test on the candidate pair, in normalized closure at any fixed finite width. It accepts $z_l$ with certainty. For marginal $w$ or $z_j$ with $j\ne l$ it rejects with certainty and leaves every pair marginal of the list unchanged.
\end{lemma}
\begin{proof}
Take $x=|00\rangle$, $y=|10\rangle$, $D_0=yy^*$ and
\[
 H'=i(yx^*-xy^*),\qquad H=-i[D_0,H']=yx^*+xy^* .
\]
Choose $X$ as in Lemma~\ref{lem:lift} and a simultaneous lift $Y_0$ of $\Dm_{H',p_l}$ from Proposition~\ref{prop:quotient}. Use the generator
\[
                          Y=[X,Y_0] .
\]
On the isolated pair it projects to $\Dm_{H,p_l}$, as follows by taking the commutator with the visible generator. Its quotient Hamiltonian is $H\otimes p_l$. Consider an absent edge or a wrong colour. The quotient state is fixed already by the flow of $Y_0$ since the support of the record is orthogonal to $p_l$ and the corresponding Hamiltonian is $H'\otimes p_l$. For any triple extension $z$ of that input, discarding the spectator in simultaneous approximations gives
\[
 \Delta_{12}\exp(uY_{0,3})E_3z=\exp(uY_{0,2})\Delta_{12}z ,
\]
where the last subscript denotes the tuple component. The visible marginal along the orbit stays at $xx^*$, which commutes with $D_0$. By Lemma~\ref{lem:lift}, $X\exp(uY_0)Ez=0$ for every real $u$. Evaluation and differentiation at zero yield
\[
 XEz=0,\qquad XY_0Ez=0,\qquad YEz=[X,Y_0]Ez=0 .
\]
Hence $\exp(uY)Ez=Ez$. The initial projection $E$ preserves every pair marginal.

For the true mark the quotient under $Y$ at time $\pi/2$ has visible ray $yy^*$. Read the first site in a basis containing $|0\rangle,|1\rangle$ and accept at $|1\rangle$, using the one-site instrument with unchanged record through width two from Lemma~\ref{lem:clean}. For a wrong input the certain zero outcome can use the L\"uders branch. It fixes every pair touching that site. Indeed a pure marginal $\alpha$ on one site confines the pair to its $\alpha$ block: apply a local congruence by $I-\alpha+\epsilon\alpha$, whose mass is $\epsilon^2$. Compactness gives an $O(\epsilon^2)$ norm bound, forcing constant and linear blocks to vanish.

On a longer list extend the pair and triple instructions along simultaneous subsequences. Every overlapping pair is controlled by one of the triple restrictions. Disjoint pairs are unchanged by causality because the answer is certain. This proves the claim without any inverse or time limit for a contact on a larger list.
\end{proof}

\begin{corollary}[A one-use witness]\label{cor:witness}
Under the forward assumption, \eqref{eq:leak} and \eqref{eq:return}, one use of a channel and one idle site suffice to distinguish the physical through wire from the projected wire $P_1$ with arbitrarily small error.
\end{corollary}
\begin{proof}
Use $z_1$ as input. The through wire gives $z_1$ and $P_1$ gives $w$ because both visible marginals are $\alpha$. Lemma~\ref{lem:negative} separates them. This gives probability distance one in the sense of \cite[Section~6]{qr21}.
\end{proof}

\paragraph{Reading a matching.}
Suppose every edge of a matching has the indicated marginal $z_l$ and every nonedge has marginal $w$. Use the order of the vertex indices to orient each pair. Query all candidate pairs and colours in a fixed order, skipping removed endpoints. A negative answer leaves all pair data unchanged. A positive answer gives the correct colour. Remove both endpoints. The other pairs keep their marginals by causality and certainty. Induction reads the whole matching using at most $c\binom n2$ trials. This uses no independence statement after a wrong trial. At fixed $n$ there are finitely many histories and limiting instructions. Joint approximation of the finite tree gives a single measurement with arbitrarily small worst-case error on the finite code.

\section{The exact guarantee with two finite shares}\label{sec:code}
For clarity we give the quantum upper bound first. Suppose the Hilbert space of the arriving quantum systems has dimension $m=d^b$ and there is a common receiver marginal $\sigma_R$. For any positive input $\omega$ to a decoder satisfying $\Tr_{\rm arr}\omega\le \sigma_R$, with $\Tr\sigma_R=1$,
\begin{equation}\label{eq:pinch}
 \omega\ \le\ I_m\otimes\supp\sigma_R,\qquad
 \omega\ \le\ m I_m\otimes \sigma_R .
\end{equation}
The first uses trace at most one and the support restriction. For the second, pinching in any arriving basis dominates $\omega/m$ by averaging the $m$ diagonal phase conjugations including the identity. Every diagonal block is bounded by $\sigma_R$.

Under $\LT$ the theory on these registers is ordinary complex quantum theory in normalized closure by \eqref{eq:J}. For the upper bound first fix the seed and defer the receiver's processing until arrival. The conditional prior is common to every message. Decompose it into pure states. The score is affine in the source at fixed encoding and decoding. The common receiver marginal for a pure source has rank at most $d^t$ by the Schmidt bound. Applying \eqref{eq:pinch} to each message and summing against the guessing measurement bounds the score by $\min(d^{b+t},d^{2b})=d^{b+k}$. For the lower bound use $k$ maximally entangled pairs with the $d^2$ shift and phase encodings on each, followed by a Bell measurement \cite{bw}. Use a basis word for the remaining $b-k$ sites. Truncating the code or ignoring excess labels gives the claimed score for every $M$.

The rank bound also follows from Moreno et al.\ \cite[Result~1, Eq.~(7)]{moreno}, using transmitted dimension $d^b$ and Schmidt number at most $d^t$. For orthogonal encodings with a uniformly entangled state see Wu et al.\ \cite[Sec.~IV A]{wu}. For bits sent using qubits with arbitrary prior entanglement, Nayak and Salzman \cite[Theorem~1.1]{ns} give the success bound even with interaction. We will need both inequalities in \eqref{eq:pinch} for subnormalized blocks.

\subsection{Two independent choices in a message}
Assume \eqref{eq:leak}. The following construction gives a readable alphabet of size
\begin{equation}\label{eq:alphabet}
                         d^{b+k}F_{b,t}(c) .
\end{equation}
First share $t$ independent pairs, each ordered with its sender endpoint first. Give each the record $h_1$ of \eqref{eq:marks} and the visible Bell projector onto $d^{-1/2}\sum_i|ii\rangle$. Such a state exists by rotating the visible product ray of $z_1$ with Lemma~\ref{lem:filters}. This is an existence argument for a normalized preparation. No filter is postselected during encoding. Pad unused prior sites independently.

\emph{Choice of physical endpoints.}
Choose $j$ transmitted slots and inject them into the $t$ bank positions. Reserve the corresponding sender endpoints. For the remaining $b-j$ slots make a new private state by independently preparing the marks of a chosen coloured matching and blanks at its singletons. Orient each new edge in the order of its final transmitted slots, since a mark need not be symmetric under interchange. Keep \emph{all} $t$ old sender endpoints until the visible information has been transferred. Between distinct source blocks the pair marginal is independent and has record $o$, regardless of its visible marginals.

\emph{Choice of visible word.}
The distinction between moving a visible state and routing its carrier also enters the permutation experiment of \cite[69.285]{unified}. Here we use the same first $k$ receiver sites of the bank for every word, independently of $j$ and of the physical links. Transfer the corresponding sender Bell halves to the first $k$ outgoing slots in order, and apply the $d^2$ Weyl encodings independently on each half \cite{werner}. Write basis letters in the remaining $b-k$ slots. This is an ordinary visible channel on the sender's $t+b-j$ sites: permute factors, encode, and reset unused factors to blanks. Implement it by Lemma~\ref{lem:buffer}, with the receiver's sites idle. It preserves every pair record. Route the chosen physical endpoints to the outgoing slots and discard all other sender sites. These last operations keep precisely the selected links and the new matching on arrival. We take pair reductions in their eventual output order, orienting each mark in this order at preparation. Both orders of a nonedge initially have record $o$, and Lemma~\ref{lem:buffer} preserves each of them.

\emph{Reading both choices.}
The receiver measures the $k$ prescribed Bell pairs and the $b-k$ basis letters, and visibly resets every site, including the bank, to $\alpha$. This is one instrument of Lemma~\ref{lem:buffer}. Its visible answer is certain, so every pair retains its record. Since all elementary marginals now equal $\alpha$, the full pair states are exactly $z_l$ or $w$. This includes the links to the bank, oriented from the transmitted site. The matching procedure of Section~\ref{sec:trial} reads the remaining part of the message. Neither the visible measurement nor the shared source depends on the choice of physical links.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\name/\num in {0/no bank links/2,4.25/one bank link/4,8.5/two bank links/2}{
 \begin{scope}[shift={(\x,0)}]
 \node at (0.85,1.55) {\name};
 \foreach \i/\a in {0/1,1.7/2}{
 \node[draw=blue!60!black,fill=blue!5,minimum size=7mm,circle] at (\i,.79) {$B_{\a}$};
 \node[draw=black!60,fill=black!4,minimum size=7mm,rectangle] at (\i,-.95) {$R_{\a}$};
 }
 \node at (0.85,-1.68) {\num\ patterns};
 \end{scope}
}
\draw[very thick,teal!75!black] (.37,.79)--(1.33,.79);
\draw[very thick,teal!75!black] (4.25,.42)--(4.25,-.58);
\draw[very thick,teal!75!black] (8.76,.53)--(9.85,-.6);
\draw[very thick,teal!75!black] (9.94,.53)--(8.85,-.6);
\end{tikzpicture}
\caption{One representative of each link count for $b=t=2$ and one colour. Circles are arriving sites and squares are bank sites. With no bank link, the two circles may be linked or left single. The visible Bell measurement always pairs $B_i$ with $R_i$, even in the crossed example at right. The eight patterns multiply the sixteen visible words for qubits.}\label{fig:patterns}
\end{figure}

There are $\binom bj(t)_j$ choices for the bank links at fixed $j$. Their colour was fixed by the source. The $N_{b-j}(c)$ possibilities on the remaining slots are independent. Multiplication by $d^{2k}d^{b-k}$ proves \eqref{eq:alphabet}. In particular, for $t=0$ the code gives $d^bN_b(c)$ unassisted messages. Keeping the term with $\lfloor b/2\rfloor$ edges and using Stirling's formula gives
\[
 \log_2 N_b(c)=\tfrac12 b\log_2 b+O_c(b).
\]
For the upper estimate one may choose the paired vertices in at most $2^b$ ways and pair them successively with at most $b$ choices of partner and $c$ choices of colour per edge. Thus $N_b(c)\le 2^b(bc)^{\lfloor b/2\rfloor}$. For each $b$ choose a finite implementation of the $b$-site code with worst-case error at most $1/b$. This proves the infinite-rate assertion of Theorem~\ref{th:main}. The proof uses no uniform bound on implementation cost.

\begin{corollary}[Linear sharing]\label{cor:growth}
For fixed $c$ and $t=\lfloor\gamma b\rfloor$ with $\gamma\ge0$, the logarithm of \eqref{eq:alphabet} is
\[
       \frac{1+\min\{1,\gamma\}}{2}\, b\log_2 b+O_{c,d,\gamma}(b).
\]
\end{corollary}
\begin{proof}
Each summand of \eqref{eq:F} has logarithm at most $(b+j)\log_2 b/2+O_{c,\gamma}(b)$, using $(t)_j\le t^j$ for $j\ge1$ and $\binom bj\le 2^b$. For the lower bound take $j=k$. Then $(t)_k\ge k!$ and the matching term contributes $\tfrac12(b-k)\log_2(b-k)+O_c(b)$, with $0\log 0=0$. Stirling's formula gives the result also at $\gamma=0,1$.
\end{proof}

\section{Sharpness for every size of the two shares}\label{sec:sharp}
We construct one model for each $d\ge2$ and $c\ge1$. The matching constructions in \cite[Proposition~77.14]{unified} and \cite[Proposition~24]{qr11} used qubits and a single colour. The following version allows a direct upper bound even on protocols that adapt to the visible state.

\begin{theorem}[Coloured matching models]\label{th:sharp}
For each $d,c$ there is a theory satisfying elementary readout and reversible contact placements at every width for which $r=c$ in \eqref{eq:defrc}, and
\begin{equation}\label{eq:exact}
  \dim V_n=d^{2n}N_n(c),\qquad
  S_{b;a,s}(M)=\min\{M,d^{b+k}F_{b,t}(c)\}.
\end{equation}
\end{theorem}
\begin{proof}
\emph{States and devices.}
Use one matrix block of order $d^n$ for each coloured matching $J$ on $n$ sites. The states are positive lists $(z_J)$ of total trace one. Independent products tensor matrices and take disjoint unions of matchings. Discard traces out the removed factors and deletes every edge incident with a removed site, adding blocks that become identical. Permutations relabel the vertices and the matrix factors. Allow arbitrary preparations and one-site quantum instruments acting identically on every label and keeping that carrier. A destructive outcome deletes the carrier and its incident edge. A new carrier can be prepared independently. Take the closure of these primitives and the contact below under finite circuits, conditioning, randomization and coarse-graining.

Write $\sw$ for the Hilbert space swap. When the tested pair has colour $l$, including $l=0$ for an absent edge, the ordered contact acts on the two visible factors by conjugation with
\[
                       \exp(-it\,2^l\sw)
\]
and leaves the whole matching fixed. Disjoint operations commute, since deleting an endpoint cannot alter an edge internal to a disjoint list. The rules respect independent insertion and discard of untouched sites. At fixed input and output types there is finite process span even over all spectator sizes. On a refined history, surviving input carriers follow a partial injection into output slots. External links follow their endpoints or disappear, and their partners cannot be inspected. The finitely many routings and internal labels together with the visible linear maps specify the action. Positive normalized tests are obtained at every width.

The independent contact is the ordinary partial swap. Both slope families are $x\mapsto-i[p,x]$. They vary and act irreducibly on traceless Hermitians by simplicity of $\mathfrak{su}(d)$, since settings span the Hermitians. The product table represents a unitary conjugation in fixed bases and has zero log-determinant curvature. Every placement is reversible.

\emph{Elementary readout.}
A fresh site next to an old one has no link to it. At time $\pi/2$ we can therefore move the old visible matrix onto a fresh site without relabelling either endpoint. Transfer all data in this way and perform product tomography on the fresh sites. The old sites retain their matching. To read an old pair, put $|0,1\rangle$ on its endpoints by site-preserving resets. Starting with $l=0$, test in increasing order at time $\pi/2^{l+1}$ after each reset. Colour $l$ swaps the two unequal values with certainty. Higher colours do nothing up to phase. Lower colours have already been excluded. The basis measurement keeps both sites and the matching. Reading all pairs gives the entire matching, and joint statistics with the transferred visible data separate the original lists.

The pair algebra in Proposition~\ref{prop:quotient} is diagonal in the $c+1$ blocks. Indeed all generating actions are blockwise and $\Sch$ contains the diagonal vector $(2^l)_{l=0}^c$ from the traceless part of the swap. Its entries are distinct, so the generated algebra is the full diagonal algebra by polynomial interpolation. The initialized record is supported on the absent block. Thus both deficits in \eqref{eq:defrc} equal $c$. The state-space dimension follows by counting blocks.

\emph{Upper bound with assistance.}
Fix a code and the shared classical seed, and defer receiver processing until arrival. By linearity decompose the common conditional prior into single matchings with pure visible states and bound the score separately for each component. There are at most $t$ receiver endpoints of crossing edges in a component, and its receiver matrix marginal $\sigma_R$ has rank at most $d^t$. The sender may drop a crossing edge or route its sender endpoint to one of the $b$ output positions. No local primitive can create a new link to the receiver, copy an endpoint, or change the colour of a surviving link. The receiver's internal matching stays fixed. For a fixed prior component the same set of candidate receiver endpoints works for every message and every encoding history. Thus the number of possible matchings $J$ on arrival is at most $F_{b,t}(c)$. Allowing all colours on the remaining internal edges only increases the bound.

For message $x$ let $\omega_{x,J}$ be its subnormalized matrix in block $J$. Causality gives
$\sum_J\Tr_{\rm arr}\omega_{x,J}=\sigma_R$ for every $x$. The receiver's decision is a quantum measurement in each block, because its rows are positive on every matrix in the block and sum to trace. By \eqref{eq:pinch}, the score contributed by one block is at most $d^{b+k}$. Summing over the possible blocks and then averaging the prior decomposition proves the upper bound. Fixing the component first is essential: neither the set of possible crossing partners nor the rank estimate need hold for the mixture. The code in Section~\ref{sec:code} proves the reverse inequality. This completes Theorem~\ref{th:main} as well.
\end{proof}

\paragraph{A qubit example.}
Table~\ref{tab:counts} specializes the sharp values to one colour. With a single transmitted site, enlarging just one share beyond the other cannot improve this universal guarantee. With $b=t=2$ the factor eight in Figure~\ref{fig:patterns} is attainable even though the two visible Bell pairs are read in a predetermined order.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$b$ & $t$ & Visible words & Patterns & Readable labels & $\dim V_b$\\
\midrule
1&0&2&1&2&4\\
1&1&4&2&8&4\\
1&3&4&4&16&4\\
2&0&4&2&8&32\\
2&1&8&4&32&32\\
2&2&16&8&128&32\\
3&2&32&22&704&256\\
4&0&16&10&160&2560\\
\bottomrule
\end{tabular}
\caption{Sharp bounds for $d=2$ and $c=1$. The last column gives the real dimension of the transmitted state space before normalization, excluding the receiver's initial share.}\label{tab:counts}
\end{table}

\section{What happens when the hypotheses are removed?}\label{sec:limits}
The calibrated interaction on an isolated pair does not by itself enforce the capacity conclusion. We examine separately the roles of elementary readout and marginal recurrence.

\subsection{Reversible dynamics with incomplete elementary readout}
Use the noiseless relative signs of \cite[69.76 and 69.86]{unified}, also discussed in \cite[Section~7.2]{qr21}. On $n$ sites take lists of positive $d^n$-dimensional matrices $z_x$ indexed by bit strings $x$, with $z_x=z_{\bar x}$ for bitwise complementation and total trace one. Use independent products, permutations, discard, arbitrary invariant preparations, individual bit flips, and all visible quantum instruments on a list acting identically on every string. Permit joint destructive measurements depending on the string, with every reported effect invariant under complementation. The visible partial swap leaves the bits fixed. These primitives extend to linear maps on the full matrix lists, covariant under global complementation, with identity on idle factors. Composition therefore gives a finite-dimensional process span at fixed types.

Joint destructive tests separate all states. But every elementary detector sees only the visible matrices. Indeed on one site a visible outcome probability is independent of the input bit by covariance, including for a derived one-site device, and the contact is bit blind. Pulling back product readings proves the assertion. Already on two sites the same visible state may have equal bits or opposite bits. All placements are reversible and the calibration is unchanged.

The exact rates are
\[
                C=\log_2 d+1,\qquad C_{\sh}=2\log_2 d+1 .
\]
Unassisted, the $2^{b-1}$ complementary pairs of strings are readable along with the visible basis word. The block trace bound gives the converse. With assistance take $b$ Bell pairs with all $2b$ bits equal to a common fair bit. Flip each transmitted bit as desired, and combine these choices with the visible Weyl words. The receiver can read relative signs and the Bell words. For the upper bound, retain each possible arriving string separately and regard the receiver's reference string as a classical register in its visible state. Summing over the arriving strings gives a common receiver marginal after tracing the arriving matrices. Thus \eqref{eq:pinch} bounds the score by $d^{2b}$ per arriving string, also for arbitrary finite prior shares.

\subsection{Complete elementary readout with losses on a triple}\label{sec:loss}
The next example uses the overlapping erasures and clock comparison of \cite[69.94--69.95]{unified}. We use a partial swap, allow site-preserving instruments and keep the isolated contact fixed for all clock rates. It is useful that a sender cannot manufacture a new link to an idle site.

\begin{proposition}[Finite rates and exact small-loss constants]\label{prop:clock}
For every $d\ge2$ there is a family indexed by $\lambda\ge0$ with the same state spaces, elementary readout and isolated contact, and $\dim V_n=d^{2n}N_n(1)$. At zero loss the model has the sharp scores of \eqref{eq:exact} for one colour. For $\lambda>0$ put $\theta=\min\{\lambda,1\}$ and $A_\lambda=1+2\theta/(\lambda\ln 2)$. The rates satisfy
\begin{align*}
 \log_2 d+\tfrac12&\le C\le \log_2 d+A_\lambda+\tfrac12\log_2(1/\theta),\\
 2\log_2 d+1&\le C_{\sh}\le 2\log_2 d+A_\lambda+\log_2(1/\theta).
\end{align*}
For fixed $d$, taking the coding limit at each $\lambda>0$ first, we have
\begin{equation}\label{eq:leaders}
 \lim_{\lambda\downarrow0}\frac{C}{\log_2(1/\lambda)}=\tfrac12,\qquad
 \lim_{\lambda\downarrow0}\frac{C_{\sh}}{\log_2(1/\lambda)}=1 .
\end{equation}
With one site initially held by each party and one transmitted site, the largest readable alphabet has size $2d^2$ at every loss rate.

\end{proposition}

\begin{proof}
Keep the one-colour model of Theorem~\ref{th:sharp}, replacing the marked contact by identity. At every loss rate also allow arbitrary visible quantum instruments on a fixed list, identical on all blocks and leaving all labels and carriers in place. On an extension they act by the same branch tensored with identity on all idle visible factors, preserving even links to idle sites. Their availability is an explicit part of this model. On the unmarked pair use $e^{-it\sw}$. During a contact a common, unobserved Poisson clock of rate $\lambda$ deletes, at each tick, all edges having exactly one endpoint in the contacted pair. The internal edge survives. Clock ticks do not change the visible state or the Hamiltonian in use. Independent contacts use independent increments. The rules give forward semigroups. Disjoint contacts commute even if they may erase the same edge, since neither affects the other's internal label. They also respect operations on disjoint sites, independent insertion and spectator discard. A partial injection of surviving carriers, with a mask for erased external edges, gives the same finite span argument as before. On the isolated pair no mark can be lost. On a triple with contact $12$ the weight of edge $13$ decays by $e^{-\lambda t}$, violating \eqref{eq:return} for $\lambda>0$.

To establish elementary readout, use local site-preserving measurements with product outcome $f$ on the visible matrices and reset the sites. For any proposed matching $E$ test its disjoint edges on $|0,1\rangle$ using time $\pi/2$. The two visible letters exchange precisely on an absent edge. None of these tests can erase another proposed edge. The joint probability of $f$ and all presences is
\[
                         \sum_{J\supseteq E} f(z_J).
\]
Descending by inclusion recovers each $f(z_J)$. Product outcomes span on the visible matrices, proving separation without a primitive joint label reading.

At $\lambda=0$ the proof of Theorem~\ref{th:sharp} works with speeds $1,0$. The enlarged visible operations cannot change the possible patterns. For every $\lambda$ the single-edge test reads $2d^2$ messages unassisted on two sites, by first reading and resetting their visible basis word. With one shared marked Bell pair the sender can keep the edge or move its Bell half to an independent new carrier by a purely visible swap and discard the original carrier. Apply the Weyl encodings. The receiver reads and resets the Bell state by a label-independent instrument, then tests the single edge. These procedures require no contact across distinct code blocks. They give the two constant lower bounds.

The arrival-block upper bound of Theorem~\ref{th:sharp} still applies at every $\lambda$. Erasures only remove links, and the extra visible instruments preserve carriers. For $a=s=b=1$ there are at most two arrival blocks, each contributing at most $d^2$ by \eqref{eq:pinch}. This proves the single-pair optimality claim. The rate upper bounds and the small-loss estimates are proved in Appendix~\ref{app:clock}.
\end{proof}

\paragraph{Scope.}
The finite message counts are operational suprema. They give no bound on the number of contacts or auxiliary sites needed at a prescribed accuracy. The condition on triple marginals controls a potential disturbance of neighbouring pairs. It does not require a specified architecture on larger registers. The limits in \eqref{eq:leaders} concern the one-colour erasure model only. Its lower-order terms and the optimal implementation cost of matching trials remain open here.

\paragraph{AI use disclosure.}
ChatGPT (OpenAI) assisted with the development and checking of mathematical arguments, including the small-loss estimates, as well as examples, literature searches, verification code, drafting, simulated review and \LaTeX{} preparation.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (Grant No.~12571003).

\appendix
\section{Decoding in the presence of erasure}\label{app:clock}

We prove the remaining claims of Proposition~\ref{prop:clock}. Each true edge can be identified for the first time only once. Charging a factor of $\theta^{-1}$ per such discovery yields the constants in \eqref{eq:leaders}. The estimate must apply to arbitrary adaptive receivers, including those who keep revisiting a suspected edge for very short times.

\subsection{A comparison with a common quantum decoder}
By interchange defer all receiver operations until arrival and fix any shared classical randomness. Let $b$ carriers arrive. Give the comparison decoder the receiver's internal matching, and track the labels of any independent preparations it supplies. An unknown edge must initially touch an arriving carrier. The comparison decoder is never told which of those edges exist. It knows the visible matrices only as quantum inputs. Reference labels may be used as a classical register. The reference marginal including this register is independent of the message by causality.

Serialize disjoint operations using interchange. Follow the original $b$ carriers through permutations until consumption. Call each active for the clock until its first contact tick or its removal. Charge the time of a contact whenever it touches an active carrier. Before decoding, sample two independent sequences of exponential waiting times of rate $\lambda$, independently of the message, the input and all other randomization. Run one clock on accumulated charged time and the other on accumulated uncharged time. Pause the unused clock, retaining its residual waiting time. At each tick update the marks and recompute the charging rule. Before fixing the sequences, conditional on the history revealed up to a segment, the two residual waits are independent exponentials. Indeed the running clock either renews or is conditioned only to exceed the elapsed time, and the paused clock is untouched. This gives the prescribed contact law even when later durations and pairs depend on earlier outcomes. The charging rule itself uses no hidden label or decoding guess. Each charged tick retires at least one carrier. Thus, for fixed realizations of the two clocks, all paths have total charged duration bounded by
\begin{equation}\label{eq:clock}
             T=\sum_{i=1}^b E_i,\qquad E_i\ \text{independent exponential variables of rate }\lambda
\end{equation}
from the charged clock.

The comparison decoder maintains a list of known present edges. Initially it includes the reference matching. At each new independent preparation sample its block according to the block traces, prepare the corresponding normalized visible state and add its matching privately. An unlisted pair without an active endpoint is absent. Other unlisted pairs are unresolved. Delete known edges whenever the rules require it. At a charged tick the internal edge survives. If its status was unresolved immediately before the tick, make a fair binary guess before retiring the contacted carriers. List the edge if the guess is positive. When bounding the true process keep only the correct guess, at a factor of two. There are at most $b$ such guesses. Along consistent branches every still unknown present edge has an active endpoint: at retirement all other incident edges have been erased, and new preparations cannot create unknown links. Consequently uncharged gates are known on these branches. Guessing is part of the comparison measurement, with ordinary normalized probabilities.

\paragraph{A comparison that can identify an edge before a tick.}
Split each contact at clock ticks. Consider a charged segment of duration $u>0$. When the internal edge status is unresolved, the visible operation is conjugation by $U=\exp(-iu\mathsf S)$ on absence and by $I$ on presence. Here $\mathsf S^*=\mathsf S$ and $\mathsf S^2=I$. Put
\[
 D_u=\frac{(1+u)I-U}{u},\qquad g=1+2\theta u,\qquad B=\frac{D_u}{\sqrt{2+u}}.
\]
Since $U+U^*=2\cos(u)I$, we obtain
\[
 D_u^*D_u=\left(1+\frac{2(1+u)(1-\cos u)}{u^2}\right)I
      \ \le\ (2+u)I .
\]
Consequently $B$ is a contraction. For $\Ad_A(X)=AXA^*$ define three completely positive branches
\[
 Q_0=g^{-1}\Ad_U,\qquad
 Q_1=\frac{2\theta u}{g}\Ad_B,\qquad
 Q_\perp=\frac{2\theta u}{g}\Ad_{\sqrt{I-B^*B}} .
\]
They sum to a trace-preserving map. Keep the label unresolved on branch zero and register a present edge on branch one. The completion branch ends in a fixed decision. This is an auxiliary measurement for the converse. It does not use the true hidden label.

Continue even after an undetectably wrong guess. A detectable conflict can trigger a fixed decision. The comparison decoder retains the extra history privately, following the original public protocol on every consistent continuation.

Write $P\le_{\CP}Q$ if $Q-P$ is completely positive.
The absent case gives $\Ad_U=gQ_0$. For a present edge, $I=(U+uD_u)/(1+u)$ implies
\begin{equation}\label{eq:cp}\begin{aligned}
 \Ad_I
 &\le_{\CP}\frac{\Ad_U+u\Ad_{D_u}}{1+u}\\
 &= \frac{g}{1+u}\left(Q_0+\frac{2+u}{2\theta}Q_1\right)
 \ \le_{\CP}\ g\left(Q_0+\theta^{-1}Q_1\right).
\end{aligned}\end{equation}
The two differences are respectively
\[
 \frac{u}{(1+u)^2}\Ad_{U-D_u},\qquad
 \frac{u}{1+u}\Ad_U+\frac{u^2}{(1+u)(2+u)}\Ad_{D_u} .
\]
Both comparisons survive arbitrary identity extensions. For zero duration no comparison is needed. On a known edge, follow the appropriate gate directly.

Only the proof selects terms by consistency with the true matching. For an absent edge use only branch zero in the comparison. For a present unknown edge use both terms, updating knowledge only on the second branch. This update is correct on every branch used to dominate the true event. Once identified, an edge stays known until erasure or consumption, after which it cannot reappear. Repeated attempts using branch zero incur no discovery cost. Thus the factor $\theta^{-1}$ occurs at most $h=\lfloor b/2\rfloor$ times without assistance and at most $h=b$ times with assistance. This is where the disjointness of the initial unknown edges is used. No restriction on the number of attempts was made.

\paragraph{Uniformity of the bound.}
For fixed clocks and fixed initial matching, iterate \eqref{eq:cp} through the receiver's finite decision tree. More precisely, argue by backward induction from any consistent private history at a given public node. After applying \eqref{eq:cp}, compose both sides with the \emph{same true continuation} for the specified decision, separately for each next public outcome. These maps are completely positive with arbitrary idle systems. Now apply the induction hypothesis to each retained term with its own updated private history. A preparation is handled by the same convex sum on both sides. A correct tick guess costs at most two. Discovery costs are bounded as above and the product of $1+2\theta u$ over all charged segments is at most $e^{2\theta T}$. Thus any specified decision probability is bounded by the probability of the same decision for the common decoder multiplied by
\[
                  2^b\theta^{-h}e^{2\theta T}.
\]
Formally one expands a true history into comparison histories, keeping the indicated branches of \eqref{eq:cp} and the correct tick guesses. Each retained comparison history determines its original public history, so no leaf is counted twice. Each has the displayed pathwise bound. Summing over these histories is bounded by summing over the whole normalized comparison tree. The same tree is used for all input matchings with the given reference label. Therefore summing the input blocks leaves just the visible matrices with that label. More explicitly, write $\tau$ for the fixed clocks, $R(J)$ for the reference restriction of the initial matching and $\omega_{x,J}$ for the subnormalized incoming visible matrix under message $x$. The comparison defines one POVM $(D^\tau_{y,R})_y$ for each $R$, independent of the hidden links. With $K_\tau=2^b\theta^{-h}e^{2\theta T}$ we have
\[
 p_\tau(y\mid x)\le K_\tau \sum_J\Tr(D^\tau_{y,R(J)}\omega_{x,J}).
\]
This sum uses the state $\sum_J \omega_{x,J}\otimes|R(J)\rangle\langle R(J)|$. Its marginal on the receiver's old visible systems and the classical register is common to all messages.

For any fixed clocks, the comparison score is at most $d^b$ without sharing or $d^{2b}$ with sharing by \eqref{eq:pinch}. For almost every pair of sequences, each finite-duration path uses finitely many ticks and the conditional physical procedure is normalized. For any $\xi>0$ restrict to $T\le (1+\xi)b/\lambda$, whose complement has probability tending to zero. For $M$ messages the true mean success is at most
\[
 \Pr\{T>(1+\xi)b/\lambda\}
 +\frac{d^{vb}}M\,2^b\theta^{-h}
       \exp\big(2\theta(1+\xi)b/\lambda\big),
\]
where $v=1$ without sharing and $v=2$ with sharing. The law of large numbers at fixed $\lambda$ controls the first term. Taking the block limit and then $\xi\downarrow0$ proves the stated upper bounds. If $\liminf_{b\to\infty}b^{-1}\log_2 M_b$ strictly exceeds the corresponding bound, choose $\xi>0$ small enough to retain a strict gap. The mean success then tends to zero. For $\lambda>2$ one can instead set $\theta=1$ and average the exponential directly, obtaining the finite-block score bound $(2d^v\lambda/(\lambda-2))^b$.

\subsection{Lower bounds from partial recovery}
Take $m$ sites on each side of a bipartite matching and choose a uniform permutation $\sigma$ of $m$ elements. Without assistance send all $2m$ sites of this matching. With assistance start with $m$ prior marked pairs, permute the sender endpoints and transmit those $m$ sites. The visible matrices can be blanks. Query all $m^2$ cross pairs in a fixed order by the contact of duration $\pi/2$. Before each query reset its two endpoints to $|0\rangle,|1\rangle$ in that order. Measure in the same basis afterwards and report an edge exactly when the two letters stayed in place. Only true edges can be reported. Before its own query each true edge meets at most $2(m-1)$ other contacts at just one endpoint. Hence it survives to be read with probability at least $e^{-\pi\lambda(m-1)}$.

If $Y$ is the reported partial matching and $J$ its size, at most $(m-J)!$ permutations remain possible. In bits,
\[
 H(\sigma\mid Y)\le\mathbb E\log_2((m-J)!)\le (m-\mathbb E J)\log_2 m .
\]
By summing the survival probabilities we have $\mathbb E J\ge m e^{-\pi\lambda(m-1)}$, with no assumption of independent survival. Thus
\[
 I(\sigma;Y)\ \ge\ \log_2(m!)-m\big(1-e^{-\pi\lambda(m-1)}\big)\log_2 m .
\]
Independent repetition gives a classical memoryless channel. To recall the coding argument, for $n$ uses draw $\lfloor 2^{nR}\rfloor$ codewords independently from the input law. Decode the unique word whose information density exceeds $n(I+R)/2$. For $R<I$ the true word passes with probability tending to one by the law of large numbers. For an independent wrong word the expectation of two raised to the information density is at most one, so the union bound on false positives is at most $2^{-n(I-R)/2}$. Some deterministic codebook attains the average bound. Unused final sites can be padded. Consequently $C\ge I/(2m)$ and $C_{\sh}\ge I/m$ for each fixed $m$ and $\lambda$.

Now take $m=\lfloor1/(\lambda\ln(1/\lambda))\rfloor$ for small $\lambda$. The expected missing fraction is at most $\pi\lambda(m-1)=o(1)$, and $\log_2 m\sim\log_2(1/\lambda)$. Stirling's formula gives
\[
 \liminf_{\lambda\downarrow0}\frac{C}{\log_2(1/\lambda)}\ge\tfrac12,\qquad
 \liminf_{\lambda\downarrow0}\frac{C_{\sh}}{\log_2(1/\lambda)}\ge1.
\]
Since $\theta=\lambda$ for small $\lambda$, the additive term $A_\lambda$ is then constant. The upper bounds just proved give the reverse inequalities for the upper limits. This proves \eqref{eq:leaders}.

\end{document}